\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Gamma Conjecture II for symplectic flags of rank six},
pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\IG}{\operatorname{IG}}
\newcommand{\LG}{\operatorname{LG}}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\im}{\operatorname{Im}}
\title{Gamma Conjecture II for symplectic flags of rank six}
\author{Christopher D. Long}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a computer-assisted proof of Gamma Conjecture II for all
63 nonempty types of symplectic partial flags in rank six. In
arbitrary rank we reduce the conjecture for a flag to the
symplectic Grassmannian of its largest subspace. The proof compares
asymptotic filtrations for relative Grassmannians, including fibers
with repeated Euler values. On the four intermediate maximal
quotients in rank six, rotation reduces 641 nonzero columns to
71 outgoing solutions. We give integer certificates identifying
the resulting classes with mutations of full exceptional collections.
Together with earlier results and three small computations this
gives the conjecture for symplectic flags of rank at most six.
\end{abstract}

\section{Results and method}\label{inputs}
Let $X_D^{(n)}$ be the variety of isotropic flags of dimensions
$D\subseteq\{1,\dots,n\}$ in a complex symplectic vector space of
dimension $2n$. Write $\IG(k,2n)=X_{\{k\}}^{(n)}$, including
$\LG(n,2n)$ for $k=n$. We study the following two assertions.

\begin{theorem}\label{main}
For every nonempty $D\subseteq\{1,\dots,6\}$, Gamma Conjecture II
of Galkin, Golyshev and Iritani \cite[Conjecture 4.6.1]{GGI} holds
on $X=X_D^{(6)}$. At a tame point of the connected large-radius
big quantum germ, with lifted divisor logarithms and an admissible
phase, the ordered asymptotic classes are
$\widehat\Gamma(TX)\Ch(E_i)$ for a full exceptional collection
$(E_i)$ in $D^b(\mathrm{Coh}\,X)$.
\end{theorem}

\begin{theorem}\label{transfer}
Let $Y=X_D^{(n)}$ in arbitrary rank, let $r=\min D$ and let $V$
be its tautological $r$-bundle. If Gamma Conjecture II holds for
$Y$, it holds for $\Gr_Y(k,V)=X_{D\cup\{k\}}^{(n)}$ for every
$0<k<r$. In particular the conjecture for $\IG(\max D,2n)$
suffices for $X_D^{(n)}$.
\end{theorem}

\begin{corollary}\label{low}
Gamma Conjecture II holds for every symplectic partial flag in
ranks one through six.
\end{corollary}

\paragraph{The reduction.}
To apply Theorem~\ref{transfer}, insert the other dimensions in
decreasing order. The theorem concerns the passage from a base to
a flag over it. The hard remaining problem in general is to
construct the collections on the maximal quotients themselves.
The projective refinement of $\IG(k,2n)$ to flags of dimensions
$1,\dots,k$ gives $k!$ twisted copies of the base list
\cite[Theorem 2]{C}. A mutation of the refined collection can mix
the copies. We do not cancel them. We compare ordered classes
directly on each maximal quotient, checking every column of a
word in adjacent mutations.

The case $k=3$, $r=6$ illustrates the extra issue for the relative
comparison. In the fiber $\Gr(3,6)$ consider the two triples of
sixth roots of unity cut out by $x^3=1$ and $x^3=-1$. Both have
sum and second elementary symmetric function zero. The third
elementary symmetric function takes the values $1$ and $-1$.
Thus the parameter used to separate pairs in \cite[\S3]{L} no
longer suffices. We use higher elementary symmetric functions and
a dimension estimate for lifts of every degree.

\paragraph{Previous work.}
Gamma Conjecture II for projective spaces and ordinary
Grassmannians is due to Galkin, Golyshev and Iritani
\cite[Theorems 1.3.1--1.3.2]{GGI}. Chow proves Gamma Conjecture I
for flag varieties \cite[Theorem 1.3]{Chow}. For a different approach
to Gamma II via global Gamma-I see Hu, Ke, Li and Su
\cite[Theorems 1.1 and 1.4]{HKLS}. On the categorical side
Kuznetsov and Polishchuk construct exceptional collections of
the expected length \cite[Theorem 1.2]{KP}. Guseva and Novikov
prove fullness and the vector bundle property in the symplectic
case \cite[Theorem 1.2]{GN}. The collections used below are those
of Samokhin and van der Kallen \cite[Theorem 14.5]{SVK}.
We do not assume transitivity on full exceptional collections.

The earlier manuscripts \cite[Theorems 1--2]{C} and
\cite[Theorem 1]{L} treat consecutive dimensions starting at
one in all ranks and every flag in ranks four and five,
respectively. We use the ordinary comparison of \cite[\S\S2--4]{L}
and give the arguments needed for arbitrary subspace insertions,
sector rotation and the new finite calculations. Theorem~\ref{main}
does not require the lists computed in ranks four and five.
Corollary~\ref{low} uses that result for those two ranks.

\paragraph{Normalization.}
For a variety $X$ of complex dimension $f$, put
$\mu|_{H^{2j}}=j-f/2$, $A=E\star$ for the Euler field, and
$R=c_1(X)\cup$. The modified character is
$\Ch(v)=\sum_j(2\pi i)^j\operatorname{ch}_j(v)$, and
$\widehat\Gamma$ is the product of $\Gamma(1+\alpha)$ over
Chern roots. Use $t=1/z$. The calibrated solution of index
$v\in K_0(X)_{\mathbb C}$ is
\begin{equation}\label{cal}
 s_v(t)=S(q,\tau,1/t)t^\mu e^{-R\log t-L}g_v,\qquad
 g_v=(2\pi)^{-f/2}\widehat\Gamma(TX)\Ch(v),
\end{equation}
where $L$ here denotes cup product by the sum of fundamental
divisors times their lifted Novikov logarithms. The remaining bulk
is $\tau$. We use the large-radius normalization of
\cite[\S2]{L}. In particular $S e^{-tL}$ solves the parameter
equations with matrices $-t(h\star)$ in flat directions $h$ and
has log-free constant term $I$ at zero Novikov variables and zero
bulk. The cellular decomposition identifies the complexified
Grothendieck group with cohomology. In the conventions of
\cite[Definition 2.9 and Proposition 2.10]{IInt} and
\cite[Proposition 2.3.1, Lemma 3.4.6 and \S4.5]{GGI},
\[
 s_v'=(-A+\mu/t)s_v,\qquad
 (s_v(e^{\pi i}t),s_w(t))_X=\chi(v,w),
\]
where $(\ ,\ )_X$ is the Poincar\'e form.

At a tame point $A$ has distinct eigenvalues $u$. An admissible
phase $\phi$ gives distinct heights $\im(e^{-i\phi}u)$, ordered
decreasingly. On the lifted inverse ray $\arg t=\theta$ with
$\phi=-\theta-\pi/2$ these are $\operatorname{Re}(e^{i\theta}u)$.
The normalized asymptotic indices have upper unitriangular Euler
matrix \cite[Propositions 2.5.1 and 2.6.4]{GGI}. We call such a
list semiorthonormal. The indices are unique up to signs given
their successive spans, called prefixes. Indeed in each new span
the left orthogonal to the previous span is a line, and the
diagonal entry one fixes its generator up to sign. The elementary
change at a simple wall is, up to signs,
\begin{equation}\label{move}
               (v,w)\longmapsto(w,v-\chi(v,w)w)
\end{equation}
or its inverse. These operations lift to mutations and shifts
of a full collection. Hence one tame marking suffices
\cite[\S\S4.3--4.5 and Remark 4.6.3]{GGI}.

\paragraph{Specialization.}
We use large-radius convergence and generic semisimplicity from
Li, Liu, Yu and Zhang \cite[Theorem 1.2]{LLYZ}. Homogeneity gives
the small points used below, and tameness is dense by the local
canonical coordinates on the semisimple locus. The indices are
integral at tame markings by \cite[Corollary 5]{L}. This ordinary
statement in arbitrary rank uses successive line refinements to
obtain integrality. It does not descend objects. We review the
estimate for this step in Section~\ref{insertion}.

We also use the specialization argument of \cite[Lemma 6]{L}.
For a simple eigenvalue $u$ separated in height from every other
value, choose a metric unit eigenvector $\psi_u$ locally. The
holomorphic outgoing section solves
$(\lambda-A)y'=-\mu y$, $y(u)=\psi_u$
\cite[Lemma 2.5.4 and (2.5.6)]{GGI}. The recursion in powers of
$\lambda-u$ first solves on the complement using the bounded
inverse of $u-A$ there. At order $j>0$ the line component is minus
the projection of $\mu$ on the new complementary coefficient,
divided by $j$, since $\mu$ is skew. The resulting geometric
bound is locally uniform. The outgoing ray avoids all other poles
and the system at infinity is uniformly $O(1/|\lambda|)$, so the
Laplace solution varies continuously by polynomial growth on the
tail. The inverse calibration varies continuously as well.
Integrality on the dense tame locus makes this index constant up
to sign nearby. This argument does not require the other
eigenvalues to stay distinct.

\section{Insertion of a subspace in arbitrary rank}\label{insertion}

We prove Theorem~\ref{transfer}. We give the comparison in ordinary
cohomology, indicating precisely where the rank restrictions in
\cite[Proposition 2]{L} can be removed. The line case also works
for a gap bundle or the remaining symplectic bundle in a partial
flag. In each of these cases both $X=\Gr_Y(k,V)$ and
$\mathbb P_Y(V)$, parametrizing lines in $V$, are homogeneous.
For formal decomposition in the projective case see
\cite[Theorem 1.7]{IK}.

\subsection{The vertical asymptotic estimate}
Write $\pi:X\to Y$, $b=\dim Y$, $c_Y=c_1(Y)$, $c=c_1(V)$,
$f=k(r-k)$ and $N=\binom{k}{2}$. Use $p_i$ for the roots of the
dual of the new tautological subbundle $S$ and $H=\sum_i p_i$.
The relative first Chern class is $rH+kc$. In the ordinary Schur
lifts $s_\rho(p)$ for the $k$ by $r-k$ rectangle, let $K_Y$
count base codimension and $K_F$ fiber codimension. Write
$\mu_Y=K_Y-b/2$, $\mu_F=K_F-f/2$, so
$\mu_X=\mu_Y+\mu_F$. Let $L$ be a base divisor logarithm.
Take a small generic inverse angle $\theta$ and put
\[
 \alpha_j=\frac{\pi(k-1)+2\pi j}{r},\qquad
 \lambda_j=e^{i\alpha_j},\qquad
 W=\{j\in\mathbb Z:|\theta+\alpha_j|<\pi\}.
\]
For a $k$-subset $J=(j_1<\cdots<j_k)$ of this interval of $r$
integers use
\[
 E_J=\Sigma_{(-j_a-k+a)_{a=1}^k}S^\vee,\qquad
 U_J=r\sum_{j\in J}\lambda_j,\qquad
 L_J=L-i\Big(\sum_{j\in J}\alpha_j\Big)c .
\]
A negative last part in a Schur weight means a determinant twist.

Let $F_J(t)$ solve the vertical equation with parameters in the
cohomology of the base,
\[
 t\partial_t F_J=-r(H\star_{t^r})F_J,\qquad
 F_J\big|_{\rm initial}=t^{-rH}\widehat\Gamma(T_{X/Y})\Ch(E_J),
\]
where the initial term specifies the entire logarithmic polynomial
at order zero. Vertical maps are maps to the fibers in the
associated Grassmannian bundle, so this is the equivariant fiber
product specialized to $V$ as in \cite[\S3.1]{L}. Set
$W_J(t)=(2\pi)^{-f/2}t^{\mu_F}(t^{-kc}F_J(t))$. We need the
following estimate in the base coefficient algebra, on an open
sector about the inverse ray, in the form
\begin{equation}\label{vertical}
 e^{U_Jt}W_J(t)=
   \exp\Big(i\sum_{j\in J}\alpha_j c\Big)
                \big(\psi_J+O(|t|^{-1})\big).
\end{equation}
The vectors $\psi_J$ are orthonormal, on the lines whose fiber
characters are evaluation at the indicated $k$-subsets.

Here are details of the uniformity in \eqref{vertical}. We use
the projective estimate of \cite[Lemma 3]{L}, also used in
\cite[Proposition 4]{C}. Compare the integral representations and
equivariant Gamma normalization of \cite[\S4]{TV}. With roots $u_i$
of $V$, $d=r-1$, let $P(T)=\sum_{a=0}^d P_a(T)p^a$ be the
projective solution for the structure sheaf, before removing $T^c$,
with $p=c_1(\mathcal O(1))$. The relation
$\prod_i(p+u_i)=T^r$ in the projective quantum product and the
divisor equation give the projective pushforward
\[
 \frac1{2\pi i}\int_{\operatorname{Re}s=1/2}
                 T^{-rs}\prod_{i=1}^r\Gamma(s+u_i)\,ds .
\]
Indeed, for $D=-T\partial_T/r$, a contour shift gives
$\prod_i(D+u_i)g=T^r g$ for this integral $g$. The residues near
$s=0$ give the pushforward of
$T^{-rp}\prod_i\Gamma(1+p+u_i)$ by interpolation at $-u_i$.
The first $d$ derivatives by $D$, together with $g$, recover
$P$ triangularly since the powers through $d$ are classical.
These assertions can first be checked at distinct small roots,
then by Taylor expansion in the roots on fixed contours.

On the positive axis Mellin convolution after removing $T^c$
has phase $\sum_i y_i$ on $y_i>0$, $\prod_i y_i=1$, with
amplitude $\prod_i y_i^{u_i}$ in logarithmic volume. The minimum
at $y_i=1$ has Hessian determinant $r$ in the first $d$ logarithms.
Laplace expansion and triangular inversion give
\[
 (2\pi)^{-d/2}T^{a-d/2-c}e^{rT}P_a(T)
          =r^{-1/2}+O(|T|^{-1}).
\]
The estimates for $D^a g$ are uniform for small complex roots
after extracting $T^c$ because of exponential growth of the
phase in logarithmic coordinates. Cauchy estimates therefore
give the same bound on the finitely many coefficients used here.

For the continuation, the cyclic leading matrix of the normalized
projective equation is diagonalized by Fourier transformation.
The coefficient of $1/T$ before that transformation is
$\operatorname{diag}(a-d/2-c)+rc\,e_d e_d^{\mathsf T}$.
Its Fourier diagonal is zero. Conjugating by $I+K/T$ removes
the off-diagonal entries since the leading eigenvalues are
distinct. After centering by $e^{rT}$ the system is
$v'=(B+R(T))v$, where $B$ has entries $r(1-\zeta)$ for
$\zeta^r=1$ on the diagonal and $R(T)=O(T^{-2})$.
For $|\eta|<\pi/r$ all nonzero entries of $e^{i\eta}B$ have
positive real part. With $v_0$ the limit in the zero line, solve
\[
 v(T)=v_0-\int_T^{T+e^{i\eta}\infty}
               e^{B(T-w)}R(w)v(w)\,dw .
\]
On $|\arg T-\eta|\le\pi-\delta$ the kernel is bounded and the
integral of $\|R\|$ along that ray is $O_\delta(|T|^{-1})$.
The successive integrals have the corresponding factorial bound.
For $\eta=0$ uniqueness on the positive axis gives the original
solution. That solution already has limit $v_0$ on the $\eta$ ray,
so uniqueness identifies the continuations on overlaps. This
proves the estimate on closed subsectors of
$|\arg T|<\pi+\pi/r$, also over the finite coefficient algebra.

Now put $T_j=\lambda_j t$ with logarithm $\log t+i\alpha_j$.
With $\Delta(p)=\prod_{i<j}(p_i-p_j)$, equivariant Satake
\cite[(7.19), Proposition 7.14 and Theorem 7.16]{CV} gives
\[
 F_J(t)=(2\pi i)^{-N}
           \frac{\det(P(T_{j_a})(p_i))_{i,a=1}^k}{\Delta(p)} .
\]
Use projective representatives of degree below $r$. The sign in
the quantum parameter is $T_j^r=(-1)^{k-1}t^r$. Passing from
tautological to dual roots negates both divisor operators.
To check the constant, put $y_i=e^{2\pi i p_i}$. The Schur
character is $\det(y_i^{-j_a})/\Delta(y)$, and
\[
 \frac{\Delta(y)e^{-\pi i(k-1)H}}{(2\pi i)^N\Delta(p)}
      =\prod_{i<j}\frac{\sin\pi(p_i-p_j)}{\pi(p_i-p_j)}
      =\Big(\prod_{i,j}\Gamma(1+p_i-p_j)\Big)^{-1}.
\]
This is exactly the relative tangent correction. The alternant
lowers degree by $N$ and $kd-f=2N$. The projective estimates
therefore give \eqref{vertical} with $\psi_J$ equal to $i^{-N}$
times the Satake image of the wedge of
$r^{-1/2}\sum_{a=0}^d e^{i\alpha_j(d/2-a)}p^a$.
The pairing sign $(-1)^N$ cancels the square of $i^{-N}$.
The first $k$ power sums act on these lines by their values
on the subset by \cite[Remark 6.2.6]{GGI}. They separate the
subsets by Newton identities. All multiplications preserve
these lines, and evaluating the alternant on a subset annihilates
the other wedges by geometric summation. Evaluating the unit
then identifies the characters even when $U_J$ repeats.

\subsection{The leading product on the base}\label{horizontal}
Set the vertical Novikov variable to one with logarithm zero.
For the scaling below, $Q$ has logarithm $L$, $\tau_d$
has base codimension $d$ and $\widetilde h$ is a generic linear
combination of the elementary symmetric polynomials in $p$ of
degrees two through $k$ (zero if $k=1$). Put
\begin{equation}\label{scale}
 q_h=\varepsilon^{c_Y} Q,\qquad
 \tau_X=\sum_d\varepsilon^{1-d}\pi^*\tau_d+
                       \varepsilon a\widetilde h,\qquad
 D=\varepsilon^{K_Y}.
\end{equation}
The first expression multiplies the monomial of base degree
$\beta$ by $\varepsilon^{c_Y\cdot\beta}$. Transport the product
by $D$, that is, use $D(D^{-1}{-}\star D^{-1}{-})$.
Its limit at zero is a direct sum indexed by $J$ of the base
products at $(L_J,\tau)$, with the fiber action by the characters
in \eqref{vertical}. We prove this assertion, extending
\cite[Lemma 4]{L}.

For two inputs of base codimensions $d_1,d_2$, output of base
codimension $o$, $l$ additional base marks of codimensions $d'_i$
and $m$ additional vertical marks, the exponent of $\varepsilon$
is
\[
   c_Y\cdot\beta+l-\sum d'_i+o-d_1-d_2+m.
\]
The base insertions factor through the projection of stable maps
to $\overline M_{0,3+l}(Y,\beta)$ forgetting the vertical marks.
Their degree including the dual output is at least
$d_1+d_2+\sum d'_i+b-o$, since inversion of the Schur pairing
only adds base degree to its leading fiber dual. Convexity gives
dimension $b+c_Y\cdot\beta+l$ and the expected boundary dimensions
\cite[Theorems 2--3]{FP}. Thus the exponent is at least $m$.
This bound is independent of the degrees occurring in
$\widetilde h$. For convergence, first set $\varepsilon=1$ and
scale by a fixed small $\rho>0$, multiplying curve monomials
by $\rho^{c_1(X)\cdot\alpha}$ and each bulk component of total
codimension $d'$ by $\rho^{1-d'}$. This puts the vertical variable
and sufficiently small $Q,\tau,a$ in the convergence domain
of \cite[Theorem 1.2]{LLYZ}. The dimension equation gives a fixed
overall power of $\rho$ for each input and output. The resulting
absolute majorant therefore works also before this scaling and
uniformly for $|\varepsilon|\le1$. For $\varepsilon\ne0$ the same
argument permits small independent perturbations, scaling each
extra insertion by its base degree. These charts connect to
large radius by the grading and variation of the bulk.

In exponent zero only the fiber dual contributes. For a pure
fiber input, forgetting its mark on the base excludes equality by
one dimension if $\beta\ne0$ or $l>0$. The remaining product is
ordinary fiber quantum multiplication extended by the base
coefficients. By associativity it remains to multiply two base
classes. For $\beta=0$ the fiber unit axiom gives the classical
base contribution. For $\beta\ne0$ we have a single fiber
condition, at the output. Its pushforward is a scalar on each
component of the base moduli space since its codimension equals
the relative dimension $f+c_1(T_{X/Y})\cdot\alpha$. Compute it over
a general smooth marked map $g:\mathbb P^1\to Y$ there.

The splitting of $g^*V$ is balanced. To see this, restrict to
a dense open of constant splitting type and lift by a highest
degree line to $\mathbb P_Y(V)$. For the resulting fixed degree,
the Hom schemes of source and target of the projection are smooth
by global generation of the tangent bundles. Generic smoothness
in characteristic zero gives a surjective differential over
general $g$ on dominating components, and other components miss
$g$. If the splitting degrees are $a_1\ge\cdots\ge a_r$, the
tangent sequence gives
$H^1(\bigoplus_{j>1}\mathcal O(a_j-a_1))=0$.
After twisting, the splitting is
$\mathcal O(1)^h\oplus\mathcal O^{r-h}$, with
$0\le h<r$ and $h\equiv c\cdot\beta\bmod r$.

Put $s=\min(k,h)$ and $t_0=\max(k,h)$. The degree of a rank $k$
subbundle after twisting has the form $s-e$ with $e\ge0$, by
the splitting of the exterior power. The relative dimension is
\[
             f+kh-r(s-e)=f-s(r-t_0)+re .
\]
For $e=0$ and $h\ge k$, the subbundle is a constant $k$-plane
in the high summands after untwisting by $\mathcal O(1)$. For
$h<k$ it contains the high summands and has constant quotient
in the trivial part. Indeed at least $s$ summands have degree
one and their images lie in the high part. In both cases the
relative tangent summands have degrees at least $-1$.
Thus evaluation at the marked point identifies the smooth lifts
with the stated Grassmannian, with multiplicity one. Three marks
rigidify the source.

For $e>0$ we can discard relative dimension greater than $f$
immediately. Otherwise $re\le s(r-t_0)$, hence $e<s$ and
$e<r-t_0$. At least $s-e$ summands of the subbundle must have
degree one. Its value meets the fixed high space in dimension
at least $s-e$. This Schubert condition has codimension
$(s-e)(r-t_0-e)$, as follows by choosing an $(s-e)$-plane in
the high space and then a $k$-plane containing it. The difference
\[
 (s-e)(r-t_0-e)-\big(s(r-t_0)-re\big)=e(t_0-s+e)>0
\]
shows that evaluation has smaller image dimension than the
relative cycle. Boundary strata have strictly smaller dimension
over the general base map by \cite[Theorem 3]{FP}. Thus only the
highest lifts have nonzero pushforward.

Their class is $(\prod p_i)^{r-h}$ for $h\ge k$, the top Chern
class for inclusion in the high space. For $h<k$ it is the
Schur polynomial of shape $((r-k)^h)$, the top Chern class for
the fixed high space to map to zero in the quotient.
At the character $J$ both give $(\prod_{j\in J}\lambda_j)^{-h}$.
In the second case subtract $r$ from the first $h$ numerator
exponents in the Schur alternant and move those rows to the
bottom. The sign is $(-1)^{h(k-1)+h(k-h)}=1$. As the product of
the $k$ roots has $r$th power one, this gives precisely the
change of base monomial from $L$ to $L_J$. This proves the
assertion about the leading product.

\subsection{Recovering the ordered filtration}\label{recover}
\begin{proof}[Proof of Theorem~\ref{transfer}]
The comparison now follows the growth argument of \cite[\S3.3]{L}.
We include the estimates because convergence on compact sets does
not by itself give an asymptotic filtration.

\paragraph{Growth cuts and whole groups.}
For a real cut $a_0$ in a height gap on $t=e^{i\theta}s$, use
the subspace of solutions $O(e^{-a_0 s})$. Its dimension is the
number of heights above the cut with multiplicity, even for a
nondiagonalizable constant matrix. In fact multiply the equation
by the centering factor $e^{a_0s}$ and split into stable and
unstable spectral subspaces. Prescribe the stable projection at
$s_0$, integrating its equation forward and the other equation
backward from infinity. The propagators have bounds
$C e^{-\gamma |s-w|}$ in the corresponding directions locally
uniformly in a strict gap. The term involving the grading is
$O(1/s_0)$, so the integral operator is a contraction on bounded
functions for $s_0$ large. This gives the dimension and holomorphic
dependence of the space in fixed-time data. Moving the cut within
the gap preserves it by inclusion and dimension. Short parameter
transport costs at most $\exp(Cs\,\mathrm{length})$ by the flat
equations. Using a margin within the gap in both directions
therefore gives local constancy in index coordinates. At tame
points these spaces are exactly the prefixes by
\cite[Proposition 2.5.1]{GGI}.

Group the $J$ with equal $U_J$ and separate distinct groups
by the generic ray. First take zero bulk and
$q_h=\delta^{c_Y}$ for small positive $\delta$. At $\delta=0$
the Euler operator is triangular in base degree with the fiber
Euler operator on the diagonal. Whole-group cuts thus persist.
At fixed $t$ the calibration is polynomial in $\log\delta$ with
analytic coefficients. Indeed the radial divisor equation has
nilpotent residue $-t c_Y\cup$, and the log-free matrix at the
boundary is the vertical calibration by the vertical divisor
equation. A base divisor added to $H$ when choosing a fundamental
divisor acts by cup product in the vertical theory, so cancels
with its classical logarithm. Applying a holomorphic annihilator
of a growth space to each index in its constant interior prefix
gives zero for all $\delta>0$ small. Successive lowest Taylor
orders force every logarithmic coefficient to vanish separately.
Hence the log-free specialization lies in the boundary growth space.

For $E_J\otimes\pi^*v$ this specialization is
\[
 (2\pi)^{-b/2} t^{\mu_Y}
 \left(e^{-c_Y\log t}\widehat\Gamma(TY)\Ch(v)W_J(t)\right)
\]
by \eqref{cal} and homogeneity. The base grading acts on all the
coefficients of $W_J$. By \eqref{vertical} the copies above the cut
belong to the boundary growth space. They fill it by dimension,
using the relative basis proved below. The log-free calibration
is invertible, so these copies also span the interior prefix.
The gap remains open along the path to \eqref{scale} for small
$\varepsilon$, first varying the base logarithms on a compact
path, then the scaled bulk, by Section~\ref{horizontal}.

\paragraph{The first-order separation.}
Write $h_J=\widetilde h(\lambda_j:j\in J)$. The elementary
symmetric coordinates determine the subset, so within each
equal-sum group the $h_J$ are distinct for a generic choice.
For $k=1$ the groups already have one subset each. Put
$x=\varepsilon t$. For $U_J=U$, the centered columns satisfy
\begin{equation}\label{compact}
 Z_\varepsilon(x):=
 e^{Ux/\varepsilon}\varepsilon^{\mu_Y}
 s^X_{E_J\otimes\pi^*v}(x/\varepsilon)
 \longrightarrow
 e^{-x a h_J}s^Y_v(L_J,\tau,x)\otimes\psi_J
\end{equation}
locally uniformly on a sector about the ray away from zero.

To see this, start at zero bulk and vary $Q$ by $u^{c_Y}$.
The equation for $u\partial_u$ has coefficient $-x$ times
transported multiplication by $c_Y$ and residue
$R_0=-x c_Y\cup$ independent of $\varepsilon$. After factoring
$u^{R_0}$ on the right the analytic matrix normalized at zero
converges to that of the limiting equation. Indeed the order $l>0$
recursion inverts $l-\operatorname{ad}R_0$ with norm at most
$C/l$ by nilpotence on compact $x$ sets. With positive coefficients
bounded in norm by $M R^{-l}$, the scalar majorant solves
$u f'=CMu f/(R-u)$, $f(0)=1$. The remaining compact transport is
continuous. The initial column before the normalized transport is
\[
 (2\pi)^{-b/2}x^{\mu_Y}
 \left(e^{-c_Y\log x-L}\widehat\Gamma(TY)\Ch(v)
                       e^{Ut}W_J(t)\right).
\]
Here $\log t+\log\varepsilon=\log x$. Formula \eqref{vertical}
changes $L$ to $L_J$ inside the grading. Both the radial and the
base bulk equations limit to the translated base equations by
the leading product. Finally varying $a$ gives coefficient $-x$
times transported multiplication by $\widetilde h$, hence the
scalar shift in \eqref{compact}. Holomorphy gives convergence
after one $x$ derivative as well.

The Euler field and the leading product give
$D A_X D^{-1}=1\otimes A_F+\varepsilon A_1+O(\varepsilon^2)$,
with $A_F$ the ordinary fiber Euler operator. In
\[
 Z_\varepsilon'=\left(
 -\frac{D A_X D^{-1}-U}{\varepsilon}+\frac{\mu_X}{x}\right)
 Z_\varepsilon
\]
project onto the whole $U$-eigenspace of $1\otimes A_F$ before
taking the limit. The pole drops out. The compression of $\mu_F$
vanishes by \cite[Lemma 2.4.4]{GGI}, including on a multiple
eigenspace. The limiting columns in \eqref{compact} span that
space, so the compression of $A_1$ there is
\[
                 \bigoplus_{J:U_J=U}
                 \big(A_Y(L_J,\tau)+a h_J I\big).
\]
Choose small base data tame at the finitely many translates by
density. Generic ray and small generic $a$ separate the shifted
heights. The eigenvalues are simple for small $\varepsilon>0$.
Indeed take analytic spectral projections onto the whole groups,
subtract each group scalar, divide by $\varepsilon$ and use
simplicity at zero. This gives diagonalizers with uniformly
bounded inverses converging to eigenbases for the displayed sums.

\paragraph{Uniformity on the tail.}
Within a group subtract the earlier whole groups, already known
to be in the prefix. The remaining index subspace in that group
is constant for small positive $\varepsilon$ by the growth-cut
argument. On $x=e^{i\theta}s$, use the preceding diagonalization
of the constant part of the centered equation. The remaining
coefficient is $O(1/s)$ uniformly. Pick a cut $c_0$ in the real
parts of the exponents, with earlier entries at most
$c_0-3\gamma$ and later ones at least $c_0+3\gamma$ for some
$\gamma>0$. Gaps to external groups grow like $1/\varepsilon$.
Let $P,Q$ here denote the norms of the earlier and later components.
On a uniform tail the cone $Q\ge P$ is forward invariant. At its
boundary the derivative of $Q^2-P^2$ is positive on nonzero
solutions, since the constant part contributes at least
$6\gamma(Q^2+P^2)$ there and the error is $O((P^2+Q^2)/s)$.
In the cone $Q'\ge(c_0+2\gamma)Q$. Consequently prefix solutions
satisfy $Q\le P$ on that tail. This inequality passes at each fixed
$s$ to \eqref{compact}, where the external components vanish.
In the limiting system it gives $P'\le(c_0-2\gamma)P$ on a
possibly later tail. Thus the limiting index lies in the indicated
direct sum of base prefixes, ordered with the scalar shifts.
The dimensions agree, proving equality.

\paragraph{Objects and integral classes.}
For $m=\max W$, adding $m$ to the Schur weights produces the
partitions $(m-j_a-k+a)_a$ in the $k$ by $r-k$ rectangle once
each. The $E_J$ in increasing partition size thus restrict to
Kapranov's collection with a common determinant twist
\cite[Theorem 3.4]{Kap}, in the form \cite[Theorem 3.1]{KS}.
The functors $E_J\otimes\pi^*(-)$ are fully faithful and their
images semiorthogonal by fiberwise computation of the derived
pushforwards of $E_J^\vee\otimes E_{J'}$. They have both adjoints
by smooth proper duality. For an object in the common right
orthogonal, the pushforwards against all $E_J^\vee$ vanish. By
base change each derived fiber is zero by fullness on the fiber.
This proves fullness and in particular the asserted direct sum
of index spaces.

Use in each block a base collection for the translated marking.
To obtain the new total order select each next desired entry
from the remaining list by right-mutating the entries before it
through it. By \eqref{move} the selected entry is unchanged and
each unselected class still agrees up to sign with its initial
class modulo the selected span. Thus every prefix has exactly
the required span even for interleaved blocks. Semiorthonormality
identifies the normalized indices up to sign. This proves the
transfer. Repeated insertion proves the last assertion.
\end{proof}

For clarity, the integrality implication in the projective case
of \cite[Proposition 2 and Corollary 5]{L} uses the same estimates
without assuming realization on the base. The translated base
indices are already semiorthonormal over $\mathbb C$. The block
argument and selection on classes therefore still determine the
total indices. If the latter are integral, invert the selection
by integral mutations. The window for lines contains $j=0$,
so $R\pi_*$ on the untwisted copy gives integral base indices.
Build a complete flag from a point by lines in the symplectic
tail, then use line refinements of any partial flag and this
downward argument. An integral semiorthonormal list of full
length is a lattice basis by determinants. This proves the
ordinary integrality used in Section~\ref{inputs} without using
any cancellation assertion about mutations of objects.

\section{A sector of outgoing solutions}\label{sector}
On $\IG(k,2n)$ with $2\le k\le n$, call the nonzero Euler
values and their indices exterior. At $q=1$ with zero logarithm write $H=c_1(\det U^\vee)$ for the
Pl\"ucker class of the tautological subbundle $U$, $r=2n+1-k$,
$A=rH\star$, $R=rH\cup$, and $\mu|_{H^{2d}}=d-f/2$.
Put $a=2\pi/r$. Since $A$ raises codimension by one modulo $r$,
$e^{ia\mu}Ae^{-ia\mu}=e^{ia}A$. Thus the spectrum is invariant
under rotation through $a$. Assume all its values are simple. Allow
a multiple value at the origin. Choose a sector with lifted angular
interval $(c-a/2,c+a/2)$ whose boundaries avoid the nonzero values,
and a phase $\delta$ strictly inside with distinct exterior heights
different from zero. Let $D_0$ be the outgoing indices of the poles
in this sector, in decreasing height at $\delta$. Let $L$ denote
tensor product with $\det U^\vee$.

\begin{proposition}\label{fan}
For every integer $p$ the list
\begin{equation}\label{window}
 M=(L^pD_0,L^{p+1}D_0,\ldots,L^{p+r-1}D_0)
\end{equation}
occurs, up to signs, after mutations of a nearby tame asymptotic
basis, with the remaining indices inserted as one consecutive
block at any prescribed cut in $M$.
\end{proposition}
\begin{proof}
At $t=1/z$ the calibrated solution has the form
$s_v(t)=t^\mu F(t^r)t^{-R}g_v$ with $F(0)=I$. Thus on lifted rays
\[
             s_{L^jv}(t)=e^{ija\mu}s_v(e^{-ija}t)
\]
since $g_{L^jv}=e^{ijaR}g_v$. The grading rotation preserves the
metric and rotates the corresponding normalized eigenline, with
pole multiplied by $e^{-ija}$. Rotating the outgoing contour gives
the same statement for the Laplace section. So each group in
\eqref{window} is a list at its own phase $\delta-ja$.

Write $\beta=c+a/2-pa$ and $\phi=\beta-\pi$. The sectors tile the
lifted interval $(\beta-2\pi,\beta)$ in decreasing angle. Perturb
$c$ slightly, keeping all memberships and the seed phase fixed,
so no exterior pole lies on the middle ray $\phi$ and all boundary
and middle phases have distinct exterior heights different from
zero. Pass to a single sufficiently close tame marking. The
exterior indices at each of the finitely many seed phases agree
with the small ones by the continuity just recalled. Choose the
marking generically to separate crossings and make all end phases
admissible, using local canonical coordinates. The poles coming
from zero lie in an arbitrarily small disk.

We describe rotations on partial lists. If a pole moves earlier
or later in height order as the phase turns, its outgoing column
can change only when its own forward ray meets another pole.
This follows by deforming the outgoing contour. At a simple
crossing of two active poles the move in the restricted ordered
list is \eqref{move} or its inverse by
\cite[Corollary 2.6.6]{GGI}. The two poles are adjacent there,
and the coefficient is the Euler pairing of their two current
indices. Thus the rotation acts by internal mutations whenever no
active forward ray hits an inactive pole. A ray from an inactive
pole meeting an active pole leaves the active column unchanged.

First, if $\phi$ cuts a sector, rotate its whole group to $\phi$
internally. This is possible since the cone of the sector is
convex of width $a<\pi$. The group now splits in height order
into its poles in $(\phi,\beta)$ followed by those in
$(\beta-2\pi,\phi)$. These two portions will be treated as
separate pieces. All other pieces are whole sectors. Rotate
each upper piece to its upper angular boundary and each lower
piece to its lower angular boundary. These rotations are internal
by the same cone argument, including for a split piece initially
at $\phi$.

Start at $\beta$ with the first upper piece. Turn clockwise to
its lower boundary and append the next upper piece there. Repeat
until reaching $\phi$. At a join the earlier poles have positive
heights and the incoming poles negative heights. At every step
the active poles and their forward rays lie in the cone from the
lower boundary of the last active piece to $\beta$. The cone has
width at most $\pi$ and excludes the inactive exterior poles.
Even at width $\pi$ all active poles are strictly inside, so no
forward ray reaches zero. Uniform separation from zero follows
by compactness of the angle intervals and boundedness of the
poles, first truncating the rays outside a large disk. Thus the
same exclusions hold for a sufficiently small perturbation.
Starting at $\beta-2\pi$ and turning counterclockwise gives the
lower list by prepending pieces, with the height signs reversed.
Empty pieces cause no change.

At $\phi$ the actual basis has the upper list, the central block
and the lower list in this order. Reverse the two sweeps and the
preparatory rotations within their respective halves. Slide the
central block to the end by \eqref{move}, leaving each lower
exterior column fixed. The split pieces are now adjacent and
their initial whole-group rotation can be undone. This gives
\eqref{window} followed by the central block. Inverse moves slide
that block to any cut without changing the exterior columns.
\end{proof}

\section{The four intermediate quotients}\label{intermediate}
We give the data needed to reproduce the calculation in
\texttt{analytic.py}. The common routines are those of
\texttt{anc/flags45.py} from \cite{L}. All parameters in the table
are exact. The angles are in radians. Here $N$ is the rank of
$K_0$, $m$ is the multiplicity of zero and $s$ counts seeds.
\begin{center}
\begin{tabular}{rrrrrrrr}
\toprule
$k$&$f$&$N$&$r$&$m$&$s$&$10^4c$&$10^4\delta$\\
\midrule
2&19&60&11&5&5&1428&1917\\
3&24&160&10&0&16&0&2635\\
4&26&240&9&6&26&3364&4920\\
5&25&192&8&0&24&2717&5546\\
\bottomrule
\end{tabular}
\end{center}
We use the signed Weyl conventions of \cite[\S4]{L}. The
Schubert basis is indexed by minimal right coset representatives
$w$ of the signed permutation group modulo
$S_k\times W(C_{n-k})$, with $n=6$. Thus $N=2^k\binom nk$.
The Poincar\'e dual is the minimal representative of $-wW_P$,
where $W_P$ denotes that parabolic subgroup.
For $i\le k$ allow a sign change at $i$, an exchange of $i,j$
with $i\le k<j$ with or without changing both signs, or an
exchange of $i<j\le k$ changing both signs. Act on the right
and take the minimal representative $v$. The divisor coefficient
$d$ is two in the last case and one otherwise, by pairing
$\omega_k$ with the coroot. Add $rd$ to entry $(v,w)$ of $A$
if $\ell(v)-\ell(w)$ is $1$ or $1-rd$, and to the same entry
of $R$ only in the first instance \cite[Theorem 8.1]{BM}. For $A$ check
the multiplicity of zero and the degree of the gcd of the
characteristic polynomial with its derivative. All other values
are simple. The kernel has dimension $m$, so $A$ is diagonalizable
even at zero. This does not assert semisimplicity of the small
quantum algebra there. All moduli are below 36. At $\delta$ the
exterior heights, together with zero, have successive gaps above
$10^{-4}$. Each open sector has exactly $s=(N-m)/r$ exterior poles
by a strict argument test. Since there can be at most one pole of
each orbit in it, this also rules out boundary poles.

\subsection{The reference and the twist}
Use the full exceptional collection $B$ of Samokhin and van der
Kallen \cite[Theorems 14.5 and 14.7]{SVK}. For clarity we describe
the change in the computation of its Euler matrix. Use minimal
parabolic representatives in increasing length, breaking ties by
lexicographically first reduced word. Before triangular elimination
the characters $T_w$ have dual
\[
 T_w^*=D_{w^{-1}w_0}e^{\lambda_w},\qquad
 \lambda_w=\sum_{s_iw<w}\omega_i,\qquad
 D_i p=\frac{p-e^{-\alpha_i}s_i p}{1-e^{-\alpha_i}}.
\]
Here $w_0=-1$, and the rightmost divided operator acts first.
We recall why the character calculation gives the classes of the
specified objects. In the negative Borel convention $T_w$ is the
dual of the Joseph module $P(-w^{-1}\lambda_w)$ by
\cite[\S2.5, Definitions 3.1--3.2, Lemma 3.3 and Proposition 6.1]{SVK}.
The displayed formula follows by iterating minimal parabolic
induction in Euler characteristic. Stabilizer factors in a
nonminimal word for the weight fix the dominant monomial.

In the complete Weyl enumeration, the pairing of the $T_v$ with
the modules $Q(e_w)$ of \cite[Theorem 7.6]{SVK} is lower
unitriangular, where $e_w=w^{-1}\lambda_w$. Thus the $T_v$ form
a basis after forgetting equivariance. The cone in triangle (25)
of \cite[\S10]{SVK} is generated, allowing summands and group
representation factors, by earlier terms. Its derived pairing
with $Q(e_w)$ for the current and all later indices vanishes by
the same theorem, so the reference class differs from $T_v$
by earlier terms. For minimal representatives the characters
descend, since the Levi simple reflections are left descents of
$w^{-1}w_0$ and give invariance. A Levi invariant character is a
virtual homogeneous bundle. Pullback from the quotient is split
by pushforward of the structure sheaf along the flag fibers.
By \cite[Theorems 13.1, 14.5 and 14.7]{SVK} its image has basis
the retained reference classes, with exceptional order the
reverse enumeration. Expanding each retained $T_v$ in that basis
therefore restricts the triangular transition to the quotient.

For $g_0$ multiply the weight exponentials by the Gamma factors
of the tangent weights below and the scalar in \eqref{cal}.
In degree $\ell(w)$ the ordinary divided difference $\partial_w$
extracts the $w$-coefficient, by the projective line push-pull
calculation of \cite[\S4.1]{L}. Each simple operator
$(1-s_i)/\alpha_i$ removes the corresponding right descent when
present and gives zero otherwise. Evaluate at signed permutations
of $(1,\ldots,6)$, regular for all roots. The Taylor expansion of
$\log\Gamma(1+x)$ uses $-\gamma x$ and
$(-1)^j\zeta(j)x^j/j$ through degree $f$ for $j\ge2$.
Let $J$ be
the Poincar\'e matrix and set
\[
 K=(e^{\pi i\mu}e^{-\pi iR}g_0)^{\mathsf T}J,\qquad G_0=Kg_0.
\]
By the half-turn identity this is the Euler matrix on the $T_w$,
hence integral. Eliminate earlier terms of each $T_w$ to make it
right orthogonal to the preceding terms in the sense
$\chi(T_{\rm earlier},T_{\rm new})=0$, then reverse the order.
Write $P$ for this column operation. In the resulting basis
\[
 g=g_0P,\qquad G=P^{\mathsf T}G_0P,\qquad
 GL=P^{\mathsf T}K e^{2\pi iH\cup}g .
\]
Indeed the last expression pairs the reference with its
Pl\"ucker twist. Both $G_0$ and $GL$ are determined by unique
integer enclosures within $10^{-40}$. We check $L^{\mathsf T}GL=G$.

\paragraph{An exact check on the reference.}
The independent pairing calculation in \texttt{characters.py}
checks both Euler matrices by Weyl alternation. Set $t=1+x$
and specialize at the regular cocharacter $(1,\ldots,6)$.
Write $A_+$ for the multiset of absolute values of the positive
roots there. It consists of $2i$ and $i\pm j$ for $1\le j<i\le6$,
with the doubles taken for all $i$. At a coset representative
$w$ write $B_w$ for the signed values of the tangent weights,
$w_i+w_j$ for $i\le j\le k$ and $w_i\pm w_j$ for $i\le k<j$,
using signed one-line notation. For a character $P$, let
$P_w(t)$ denote specialization with weights $w_i$.
The desired Euler character for $P$ against $Q$ with twist
$l=0,1$ is the specialization at $t=1$ of
\[
 \sum_w \frac{P_w(t^{-1})Q_w(t)t^{l\sum_{i\le k}w_i}}
                   {\prod_{b\in B_w}(1-t^{-b})}.
\]
Indeed apply Borel--Bott--Weil \cite[Theorem 2.6]{GN}
and the Weyl character formula to irreducible Levi characters,
then extend linearly. Group the full alternation by Levi cosets. The
characters and determinant twist are Levi invariant, and the
sum over the Levi cancels its denominator by the Levi Weyl
denominator identity. The resulting character is regular at one.
Multiply by $\prod_{a\in A_+}(1-t^{-a})$. The ratio of denominators
in each term is
\[
 (-1)^{\#\{b<0\}}t^{\sum_{b<0} b}
 \prod_{a\in A_+\setminus |B_w|}(1-t^{-a}),
\]
with multiset subtraction. Divide out $x^{36-f}$ from the product,
take the coefficient of $x^f$ in the sum and divide by
$\prod_{a\in A_+}a$. All these operations use integer binomial
expansions and exact division. This tests the half-turn calculation
independently of the analytic Gamma factors. The two checks share
the underlying character conventions.

\subsection{Outgoing columns}
For each seed use the endpoint calculation of \cite[\S4.2]{L}.
Write $b=\lceil f/2\rceil$, $\eta=b-f/2$, $d=e^{i\delta}$ and
$\Lambda=256d$. The $b$-fold primitive $B_u$ of the outgoing
section with unit eigenvector $\psi_u$ satisfies
\[
 (\lambda-A)B'_u=(b-\mu)B_u,\qquad
 B_u(u+x)=x^b(\psi_u+O(x))/b!.
\]
Continue along the segments through $u+80d$ to $\Lambda$. The
second segment and the deformation of the remaining tail have
projection along $d$ at least $80-36=44$, beyond all poles.
In reference coordinates the index is
\begin{equation}\label{pair}
 G^{-1}(p(\Lambda)g)^{\mathsf T}J(\Lambda-A)B_u(\Lambda),
 \qquad
 p(\Lambda)g_v=\int_0^{\infty/d}
    e^{-\Lambda t}t^b s_v(e^{\pi i}t)\,dt .
\end{equation}
This is the integrated pairing of \cite[\S4.2]{L}, with
$\log\Lambda=\log256+i\delta$ and $|\delta|<\pi$. The endpoint at
infinity gives no remainder since $\|A\|_\infty\le63<256$.

Integration by parts writes the Laplace solution as
\[
   t^{b+1}\int_u^\infty e^{-t\lambda}B_u(\lambda)\,d\lambda .
\]
Pair its tail
from $\Lambda$ with $s_v(e^{\pi i}t)$. Upon differentiation in
$t$, the equations leave just the boundary term
\[
  -t^b e^{-\Lambda t}
  \big(s_v(e^{\pi i}t),(\Lambda-A)B_u(\Lambda)\big)_X .
\]
The pairing tends to zero at infinity by the norm bound above.
Near zero the finite segment removed from the pairing contributes
$O(|t|^{1+\eta}(1+|\log t|)^f)$ by \eqref{cal}. Thus the limit
is the full Euler pairing. Integrating the boundary term yields
\eqref{pair}.

Write $p(\lambda)=\sum_{m\ge0}\lambda^{-m-1-\eta}
P_m(\log\lambda)$. Only indices $m=j+rn$, $n\ge0$, occur on
rows of codimension $j$. Denote these rows by brackets with
subscript $j$. The initial term and the recursion for $m>j$
are
\begin{align*}
 [P_j(\ell)]_j&=\big[e^{\pi i(j-f/2)}
        \Gamma(j+1+\eta-R)e^{(\ell-\pi i)R}\big]_j,\\
 (j-m)[P_m]_j+[P_mR]_j&=[A P_{m-1}(R-(m+\eta)I)]_j .
\end{align*}
Indeed integrate the leading calibrated term on the chosen
logarithmic lift. Integration by parts gives
$(\lambda-A)p'=(-b-1-\mu)p$. Logarithmic differentiation of
$P_m$ is right multiplication by $R$, first on the initial terms,
then by the recursion. Inverting on each row uses the finite
geometric sum in $R/(m-j)$. The bounds below give local convergence
for $|\lambda|>255$. Termwise asymptotics of the integral follow
by cutting near zero and estimating the remaining exponentially
small tail. A flat difference at infinity vanishes since inverse
transport has only polynomial growth there.

In an eigenframe let $C$ be the grading matrix. For a step $h$
from $\lambda_0$ write $X_j$ for the Taylor coefficient including
$h^j$. Then
\[
    (X_j)_l=\frac{h}{\lambda_0-u_l}
                \frac{[(b+1-j-C)X_{j-1}]_l}{j}.
\]
At the initial pole $u_i$ first remove the factor $x^b/b!$ and
start with the $i$th coordinate vector. Use $j+b$ in place of
$j$ on the right on other rows and
$(X_j)_i=-(CX_j)_i/j$ on the pole row. Restore the factor after
this step.

Here are the bounds for this computation.
\begin{enumerate}
\item In the series for $p$ keep scaled terms through $m'=200$.
The initial rows use Taylor degree 26 in the shifted Gamma factor
and logarithmic exponential since $R^{27}=0$. For $m'\ge201$ the
maximum entry norm of a term is at most the previous norm times
\[
     \frac{63(m'+63.5)}{255(m'-89)}<\frac35 .
\]
In fact $\|R\|_1\le63$, and inversion on a row of degree $j$
costs at most $1/(m'-j-63)$ by the geometric sum. The numerator
bounds left multiplication by $A$ and right multiplication by
$R-(m'+\eta)I$. The norm at 200 is below $10^{-100}$. Twice this
norm bounds the remaining tail. The factor two matters for the
four-plane estimate.

\item Let $Q$ be the squarefree part of the characteristic
polynomial. Apply $(Q(x)/(x-u))(A)$ to the unit by polynomial
division, and divide by a square root of its nonzero $J$-norm.
In this notation we first form the polynomial in $x$, then
evaluate at $A$. Append a rational nullspace basis to obtain
$V$. Use the exact central metric in
$C=(V^{\mathsf T}JV)^{-1}V^{\mathsf T}J\mu V$.
The exterior diagonal vanishes by skewness, and
$\|C\|_\infty<85$. In the Taylor recurrence for $B_u$ all step
ratios with nonexcluded poles are below $0.37$. For order $j>420$
the contraction bound is $0.37(1+85/j)<1/2$. At the initial pole
factor out $x^b/b!$ and solve the pole row last, at cost at most
$85/j$ times the maximum of the other rows. Consequently one last
term in maximum norm bounds the omitted tail. Retain 500 terms
per step for $k=4$ and 420 otherwise.
\end{enumerate}

We use Arb balls \cite{Arb,Flint}, with 1100 bits for the reference
calculation, 930 for outgoing transport and 920 for the endpoint
series and pairing. Subdivisions and orders proposed by floating
point are certified by ball inequalities. Decimal conversion of
transported columns checks containment. Each coordinate in
\eqref{pair} encloses a unique integer and differs from it by
less than $10^{-16}$. Integrality and continuity from Section~\ref{inputs}
are what turn these enclosures into exact classes. Choose each
sign by making the first nonzero entry positive.

\subsection{Completion and replay}\label{completion}
In \eqref{window} choose $p$ as specified below and split $M$
after $b_*$ columns into $M_+,M_-$. Proposition~\ref{fan}
places the remaining columns in
\[
 \mathcal L=\{x\in\mathbb Z^N:x^{\mathsf T}GM_+=0,\
                                  M_-^{\mathsf T}Gx=0\}.
\]
Each certificate supplies $m$ central columns $Z$. We check that
$T=(M_+,Z,M_-)$ is unimodular and $T^{\mathsf T}GT$ is upper
unitriangular. Thus $Z$ is an integral basis of $\mathcal L$.
Indeed, expanding in $T$, the first condition kills the
coefficients of $M_+$ and the second kills those of $M_-$.
The actual central columns likewise form a semiorthonormal
basis of this lattice.

For $m>0$ let $E=Z^{\mathsf T}GZ$. The checker verifies positivity
by rational triangular factorization $E+E^{\mathsf T}=BDB^{\mathsf T}$
with $B$ lower unitriangular and $D$ positive diagonal.
To enumerate roots up to signs, solve
$\sum_i D_{ii}((B^{\mathsf T}x)_i)^2=2$ backwards in integers.
For fixed later coordinates, test integers on either side of the
minimum until the partial sum exceeds two. Retain the sign with
first nonzero entry positive. Extend lists one root at a time
subject to vanishing against earlier entries on the right.
These lists of length $m$ are precisely the semiorthonormal bases
up to signs, by determinants. Starting at the coordinate list,
breadth-first application of \eqref{move} reaches every list.
In particular we may mutate the actual central columns to the
chosen ones without affecting $M$.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$k$&$p$&$b_*$&roots up to sign&lists&moves\\
\midrule
2&$-5$&47&15&1296&748\\
3&$-4$&160&\multicolumn{2}{c}{empty block}&5125\\
4&$-4$&226&30&31250&11975\\
5&$-3$&192&\multicolumn{2}{c}{empty block}&6273\\
\bottomrule
\end{tabular}
\end{center}
The files \texttt{ig2.json} through \texttt{ig5.json} record the
matrices in sparse column form and the signed words. Starting
from the identity, \texttt{replay.py} applies \eqref{move} at
positions $i,i+1$ for a positive letter $i$, and the inverse
at those positions for a letter $-i$. The result agrees with
$T$ up to column signs in every case. This realizes $T$ by a
full exceptional collection. Reversing the central moves and
the comparison in Proposition~\ref{fan} proves the desired
realization at the common phase.

\section{The Lagrangian quotient}\label{lagrangian}
For completeness we include the separate calculation for
$\LG(6,12)$. Here $f=21$, $N=64$ and $r=7$. The verifier
\texttt{verify\_lg.py} works at $\delta=123/1000$ using
all nonzero poles at once. There are 64 simple values including
zero. The moduli are below 29, consecutive heights differ by
more than $10^{-4}$, and 30 heights are positive. Thus the
small point itself is tame.

The reference ordering is unchanged. Here the Euler calculation
uses the Weyl polynomial in arbitrary precision, as follows.
Decompose the second character into irreducible Levi characters
and verify the expansion using the longest Levi Demazure operator.
Writing $a_x$ for the monomial coefficients of the first character
and $b_y$ for the highest-weight coefficients of the second, use
\[
 \sum_y b_y\sum_x a_x\,
 \frac{D(y-x+\rho)}{D(\rho)},\qquad
 D(z)=\prod_i z_i\prod_{i<j}(z_i^2-z_j^2),\qquad
 \rho=(6,5,4,3,2,1)
\]
by \cite[\S4.1]{L}. The half-turn check on the resulting $G$
and $g$ has entrywise error below $10^{-100}$.

For \eqref{pair} use $b=11$, $\eta=1/2$, $\|A\|_\infty=42$
and $\|R\|_1=42$. Taylor degree 21 suffices in the shifted
Gamma factor and logarithmic exponential. For $m'\ge141$ the
term ratio bound is
\[
 \frac{42(m'+42.5)}{255(m'-63)}<\frac12 .
\]
The last retained term at 140 bounds the tail and has norm below
$10^{-100}$. In the eigenframe $\|C\|_\infty<24$. Thus the same
outgoing estimate holds after 400 terms. Use 920 bits, increasing
to 1408 bits with 680 terms for the twelve paths taking over 70
steps. Again every coordinate is within $10^{-16}$ of the unique
integer enclosed.

There is a single missing column at position 31. The certificate
in \texttt{certificate.json} inserts the 32nd coordinate
vector up to sign. The completed matrix is unimodular with upper
unitriangular Gram matrix. As in Section~\ref{completion} the
orthogonality equations leave just this one line and normalization
fixes the column up to sign. A separate direct calculation in
\texttt{check\_zero.py} agrees. Replay of 191 positive and
24 negative letters from the reference verifies the whole matrix.
This proves the Lagrangian case.

\section{Proofs in ranks at most six}
\begin{proof}[Proof of Theorem~\ref{main}]
For $k=1$ the quotient is $\mathbb P^{11}$, covered by
\cite[Theorem 1.3.1]{GGI}. The other five cases follow from
Sections~\ref{intermediate} and \ref{lagrangian}. For any nonempty
$D$, begin with the quotient with dimension parameter $\max D$ and
insert the other dimensions in strictly decreasing order by
Theorem~\ref{transfer}. This gives $2^{k-1}$ types with largest
dimension $k$, hence $1+2+4+8+16+32=63$ in all.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{low}]
Theorem~\ref{main} treats rank six, and \cite[Theorem 1]{L}
treats ranks four and five. In ranks one through three,
projective spaces and Theorem~\ref{transfer} leave three maximal
quotients. We include short direct checks for all three. The
first is also a smooth quadric threefold by the Pl\"ucker
embedding, covered by \cite[Theorem 1.1]{HK}.

At $\delta=123/1000$ use all simple nonzero poles in height order
as in Section~\ref{lagrangian}. The data and words in the
convention of \eqref{move} are
\begin{center}
\begin{tabular}{lrrrrrl}
\toprule
$X$&$f$&$N$&$r$&$m$&$b_*$&positive letters\\
\midrule
$\LG(2,4)$&3&4&3&1&1&$3$\\
$\IG(2,6)$&7&12&5&2&5&$5,4,6,11,10,9,8,10,9,10$\\
$\LG(3,6)$&6&8&4&0&4&$7,6$\\
\bottomrule
\end{tabular}
\end{center}
Here $b_*$ counts positive heights. In the notation of
\eqref{pair}, the moduli are below 25 and the height gaps
including zero exceed $10^{-4}$. The bounds
$\|A\|_\infty,\|R\|_1\le48$, $R^{19}=0$ give term ratios
at most $48(m'+48.5)/(255(m'-66))<1/2$ for $m'\ge141$.
The term at 140 is below $10^{-100}$. We use 920 bits,
$\|C\|_\infty<40$ and 390 terms at step ratios below $0.37$.
The same integer tests apply. For $m>0$, put
$R_0=(E+E^{\mathsf T})/2$ as in Section~\ref{completion}.
It is positive definite, so each root satisfies
$|x_i|\le\sqrt{(R_0^{-1})_{ii}}$ by Cauchy--Schwarz.
Enumeration gives one root up to sign and one list for the
first row, three roots up to sign and three lists for the second.
Each time all lists are reached by mutations. The program
\texttt{low.py} checks these calculations and the full ordered
columns against \texttt{small.json}. This proves the corollary.
\end{proof}

\section{Reproducing the calculations}
The ancillary files include \texttt{anc/flags45.py} from
\cite{L}. Use Python 3.12 on Linux with assertions enabled,
\texttt{python-flint} 0.8.0, \texttt{sympy} 1.14.0,
\texttt{mpmath} 1.3.0 and \texttt{numpy} 2.3.5. From the archive
root run the following commands. The worker count can be reduced.
\begin{verbatim}
cd anc/rank-six
python replay.py
python low.py
python characters.py 2 3 4 5
for k in 2 3 4 5; do
    python analytic.py "$k" --workers 8 || exit 1
done
python verify_lg.py --workers 8 --out regenerated.json
cmp certificate.json regenerated.json
python check_zero.py
\end{verbatim}
The first command after changing directory checks the integral
certificates for the intermediate quotients. Validating their
analytic inputs also requires the longer computations above.

\paragraph{Disclosure.}
The manuscript and programs were developed primarily with OpenAI's
ChatGPT. The proof and reference checks were automated. No human
verification is claimed.

\end{document}